\documentclass[10pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a5paper,inner=16mm,outer=16mm,top=19mm,bottom=19mm,headsep=5mm,headheight=12pt]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{18496C}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Blocks and central idempotents of periplectic q-Brauer algebras},pdfauthor={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\kk}{\Bbbk}
\newcommand{\cat}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}
\newcommand{\TT}{\mathcal T}
\newcommand{\PPall}{\widehat{\PP}}
\newcommand{\WW}{\mathcal W}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\id}{\mathbf 1}
\newcommand{\emp}{\varnothing}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\chess}{\operatorname{ch}}
\newcommand{\core}{\operatorname{core}_2}
\allowdisplaybreaks[2]
\title[Blocks of periplectic $q$-Brauer algebras]{Blocks and central idempotents of periplectic $q$-Brauer algebras}
\date{27 December 2026 \quad AI-generated research draft}
\begin{document}
\begin{abstract}
We determine the blocks of the periplectic $q$-Brauer algebra in
every rank over a field of characteristic different from two. For even
or infinite quantum characteristic the invariant is the $2$-core.
For odd finite quantum characteristic only a bounded list of staircase
cores separate from the principal block. We construct the block
idempotents as symmetric polynomials in the Jucys--Murphy elements.
The construction uses an interval property of up--down tableaux and
integral interpolation over a deformation of the parameter. Retractions
onto smaller ranks and type $A$ Hecke blocks prove primitivity. We give
a coefficient formula for the projections, count the dimensions of
the associated morphism spaces and determine the indecomposable
direct factors of the locally finite-dimensional module category.
\end{abstract}
\maketitle

\section{Introduction}

The periplectic $q$-Brauer algebra of Ahmed, Grantcharov and
Guay~\cite{AGG} occurs in the invariant theory of the quantized
enveloping superalgebra of type $P$. Rui and Song~\cite{RS} realized
it as an endomorphism algebra in a diagram supercategory and
classified its blocks in the range where the type $A$ Hecke algebra
of the same rank is semisimple. In the classical specialization $q=1$,
Coulembier~\cite{C} and Barbier, Cox and De Visscher~\cite{BCV}
determined the blocks, including the small odd characteristic case.
We address arbitrary nonzero $q$, including the range of
quantum characteristics at most the rank. Even finite quantum characteristic
has no counterpart at $q=1$ in the characteristics under consideration.

Let $\kk$ be algebraically closed with $\operatorname{char}\kk\ne2$,
let $q\in\kk^\times$, and write $B_n=B_{q,n}$. Set
\[
 e=\min\{d>0:1+q^2+\cdots+q^{2(d-1)}=0\},
 \qquad \min\emp=\infty.
\]
Thus $e$ can be finite even when $q^2=1$, in which case its finite
value is the characteristic of $\kk$. For $n>0$, let
\begin{align*}
 \PP_n&=\{\lambda:1\le|\lambda|\le n,\ n-|\lambda|\in2\ZZ\},\\
 \PP_n^e&=\{\lambda\in\PP_n:\lambda_i-\lambda_{i+1}<e
 \text{ for all }i\}.
\end{align*}
All partitions are extended by zeroes. The set $\PP_n^e$ indexes the
simple right $B_n$-modules $L_n(\lambda)$ in the convention
of~\cite{RS}. Define
$\rho_a=(a,a-1,\ldots,1)$, $\rho_0=\emp$, and $h_a=a(a+1)/2$.
Write $\core(\lambda)$ for the partition obtained by successively
removing rim dominoes.

If $e$ is finite and odd, call $\rho_a$ \emph{exceptional at rank $n$}
when
\begin{equation}\label{exception}
 a\ge2,\quad n-h_a\in2\ZZ_{\ge0},\quad
 2a-1<e,\quad n<h_a+e-2a.
\end{equation}
For later use let $\PPall_n$ include the empty partition when
$n$ is even, so that
$\PPall_n=\{\lambda:|\lambda|\le n,\ n-|\lambda|\in2\ZZ\}$.
Define a class function $\cl_n$ on $\PPall_n$ as follows.
For even or infinite $e$, set $\cl_n(\lambda)=\core(\lambda)$.
For odd finite $e$, retain $\core(\lambda)$ if it is exceptional
and assign the symbol $\ast$ to all other partitions.

\begin{theorem}\label{main}
For $n>0$, two simple $B_n$-modules lie in the same block
if and only if their labels have the same value of $\cl_n$.
Each resulting block idempotent is a symmetric polynomial in
the Rui--Song Jucys--Murphy elements. Formulas~\eqref{poly}, \eqref{evenformula}
and~\eqref{oddformula} give such polynomials over the ground field. All these block idempotents
are absolutely primitive as central idempotents.
\end{theorem}

For $n=0$ the algebra is $\kk$ and we give its single block the
value $\cl_0(\emp)$. When $e$ is finite and odd we
call the block labelled $\ast$ principal. It contains the label
$(1)$ for $n$ odd and $(1,1)$ for $n>0$ even. The exceptional
inequalities reproduce the classical ones of~\cite[Theorem~8.10]{BCV}
when $q=1$ in odd positive characteristic. The proof of primitivity
below adapts their rim-hook moves. Our separation argument works
with all up--down words ending in a class, and yields actual central
idempotents. This is useful since even the sum of the Jucys--Murphy
elements can fail to be central~\cite[\S7.2]{RS}.

The same projections measure the dimensions of the individual
blocks. Write $t_n(\lambda)$ for the number of up--down tableaux
of length $n$ ending in $\lambda$, including the empty endpoint.
For the primitive central idempotent $b_{n,C}$ of class $C$ we prove
\begin{equation}\label{blockdim}
       \dim_\kk B_n b_{n,C}=
       \sum_{\substack{\lambda\in\PPall_n\\ \cl_n(\lambda)=C}}
            t_n(\lambda)^2 .
\end{equation}
The empty partition contributes to the dimension in positive even
rank despite having no simple module there. A more general formula
in Theorem~\ref{rect} computes the dimensions between two block
idempotents at different ranks. We also compute the joint spectral
multiplicities of the Jucys--Murphy elements.

Let $A$ be the locally unital algebra of the periplectic $q$-Brauer
category. As in~\cite[\S5]{RS}, we forget the super grading and take
locally finite-dimensional right modules. For this infinite category
we specify the notion of block. We consider its decomposition into
indecomposable direct factors. This also determines the relation on
simples generated by common indecomposable modules, as proved below.
Rui and Song~\cite[\S8]{RS} use the relation generated by nonsplit
extensions of pairs of simples. We do not assume the two relations
agree in a category that allows modules of infinite length.

\begin{theorem}\label{catthm}
The category of locally finite-dimensional right $A$-modules is
a product of indecomposable categories, indexed by $2$-cores if
$e$ is even or infinite, and by the two parities of the size of
a label if $e$ is odd and finite. Within each factor the simple
objects are connected by chains of pairs of simple subquotients
of common indecomposable modules.
\end{theorem}

\section{Preliminaries}

\subsection{Algebras and their corners}
In the notation of~\cite[Definition~3.3]{RS}, $B_n$ has generators
$T_i,E_i$ for $1\le i<n$. Write $s=q-q^{-1}$. The relations are
\begin{align*}
 &(T_i-q)(T_i+q^{-1})=0,\qquad E_i^2=0,\\
 &E_iT_i=-q^{-1}E_i,\qquad T_iE_i=qE_i,\\
 &T_iT_{i+1}T_i=T_{i+1}T_iT_{i+1},\\
 &E_iE_{i+1}E_i=-E_i,\qquad E_{i+1}E_iE_{i+1}=-E_{i+1},\\
 &T_iE_{i+1}E_i=-T_{i+1}E_i+sE_{i+1}E_i,\\
 &E_{i+1}E_iT_{i+1}=-E_{i+1}T_i+sE_{i+1}E_i,
\end{align*}
whenever defined, and generators with indices differing by at least
two commute. Killing the $E_i$ gives the type $A$ Hecke algebra
$\HH_n$. Rescaling $T_i$ to $qT_i$ gives the normalization with
eigenvalues $q^2$ and $-1$.

We recall the structural results used in the proof. References to
numbered results of~\cite{RS} use the arXiv version. In the
periplectic $q$-Brauer category $\cat$ of~\cite[Definition~2.2]{RS},
objects are nonnegative integers and
\[
 \id_m A\id_r=\Hom_{\cat}(r,m),\qquad
 B_m=\id_m A\id_m.
\]
Composition is multiplication, with the right factor applied first.
There are no morphisms between opposite parities. The diagram
basis and endomorphism theorem~\cite[Theorems~2.9 and~4.9]{RS}
give finite free morphism spaces, compatible with change of the
coefficient domain, with $\operatorname{rank} B_m=(2m-1)!!$.
In particular we may vary the invertible parameter over a formal
power series ring.

For $1\le r\le n$ and $n-r$ even, choose $i:r\to n$,
$p:n\to r$ with $pi=\id_r$. For a single increase by two,
insert a cup next to the last strand and contract one of the new
strands with the old last strand. The snake relation gives the
identity up to a sign, absorbed into $p$. Iterate this construction.
It works over the coefficient ring. Put $f=ip$. Then
\begin{equation}\label{corn}
 fB_nf\simeq B_r,\quad y\longmapsto pyi,
 \qquad
 (M\id_n)f\simeq M\id_r,\quad v\longmapsto vi
\end{equation}
for any right $A$-module $M$. The inverse maps are $x\mapsto ixp$
and $w\mapsto wp$. For $b\in Z(B_n)$, its action on the corner
is that of the central element $pbi\in B_r$. Indeed $b$ commutes
with $f$ and every $ixp$. In particular $b\mapsto pbi$ preserves
products of central elements.

By~\cite[Theorem~5.6, Lemmas~5.7--5.8 and Theorem~5.9]{RS},
the simple $A$-modules are $L(\lambda)$ for the $e$-restricted
partitions, including $\emp$. The latter label gives a simple
supported at zero. For $n>0$ the nonzero evaluations
$L_n(\lambda)=L(\lambda)\id_n$ are the simple $B_n$-modules
indexed by $\PP_n^e$. If $r=|\lambda|>0$, then $L_r(\lambda)$ is
the simple Hecke module $D^\lambda$ inflated along
$B_r\to\HH_r$. In particular~\eqref{corn} identifies
$L_n(\lambda)f$ with $D^\lambda$ for this choice of $r$.

\subsection{Hecke algebra input}
Let $S^\lambda$ be the Murphy cell module for $\HH_r$ as
in~\cite[\S6.1]{RS}. Its standard-tableau basis works over
the coefficient ring and commutes with specialization
\cite[Theorem~3.20]{M}. It is simple for a parameter of infinite
quantum characteristic. For an $e$-restricted label it has simple
quotient $D^\lambda$. The residue criterion for type $A$ comes from the block
theorem~\cite[Theorem~2.11]{LM}. If two partitions of $r$ have
equal multisets of contents modulo $e$, their cell modules are
in the same Hecke block. Here the content of $(i,j)$ is $j-i$.
At level one the residues in that theorem are powers of $q^2$
when $q^2\ne1$ and additive contents in the field when $q^2=1$.
Dualizing the Specht convention preserves the equivalence, as
does transposing both labels, which negates every content.

\subsection{Jucys--Murphy elements}
For clarity, in the recursion of~\cite[(7.2)--(7.3)]{RS} write
$Y_1=E_1$ and $Y_i=T_{i-1}T_iY_{i-1}T_iT_{i-1}$ for $2\le i<n$.
The commuting elements in question are
\[
 x_1=0,\qquad
 x_{i+1}=T_ix_iT_i+T_i+q^{-1}Y_i\quad(1\le i<n).
\]
A length $n$ up--down tableau $t$ starts at $\emp$ and adds or
removes one box at each step, staying among partitions. Define
$d_j(t)$ to be the content of the box for an addition and the
content minus one for a removal. For an invertible variable $u$ put
\begin{equation}\label{eig}
 \alpha_d(u)=u\frac{u^{2d}-1}{u^2-1}\in\ZZ[u,u^{-1}].
\end{equation}
The expression denotes the Laurent polynomial after cancellation,
including for negative $d$. Thus $\alpha_d(q)=qd$ if $q^2=1$,
and in all cases $\alpha_c(q)=\alpha_d(q)$ precisely when
$c\equiv d\bmod e$, with equality of integers for $e=\infty$.

Write $C_n(\lambda)$ for the standard right module
of \cite[Theorem~6.4 and Lemma~6.6]{RS} and $\TT_n(\lambda)$ for
the set of up--down tableaux ending in $\lambda$ at step $n$.
For every $\lambda\in\PPall_n$, including the empty partition,
this module has a triangular basis indexed by $\TT_n(\lambda)$
with joint diagonal entries given by~\eqref{eig} and $d_j(t)$,
by \cite[(7.7) and Theorem~7.8]{RS}. We use this assertion only
at a parameter $u$ of infinite multiplicative order. In particular
we make no division by $q^2-1$ at a specialization.

We use the following two facts over an algebraically closed field
with such a parameter $u$.
\begin{enumerate}
\item The joint diagonal entries of $x_1,\ldots,x_n$ on
$L_n(\lambda)$ are among
\[
 \big(\alpha_{d_1(t)}(u),\ldots,\alpha_{d_n(t)}(u)\big)
 \quad\text{for tableaux ending in $\lambda$}.
\]
Indeed the standard module surjects onto $L_n(\lambda)$ by
\cite[Theorem~5.6 and Lemma~6.6]{RS}, since $S^\lambda=D^\lambda$
at this parameter. Passing the triangular flag to a quotient gives
the assertion.
\item The blocks at this parameter are exactly the $2$-core
classes \cite[Theorem~8.5(2)]{RS}.
\end{enumerate}
We need neither semisimplicity of $B_n$ nor a claim that every
symmetric polynomial in the $x_j$ is central.

\section{Separation by residue multisets}

For a partition $\lambda$ put
\[
 \chess(\lambda)=\sum_{(i,j)\in\lambda}(-1)^{j-i}\in\ZZ.
\]
A rim domino has one box of each parity. A partition admitting no
rim domino is a staircase, since a gap of at least two in successive
parts permits a horizontal domino and equal consecutive positive
parts permit a vertical one at the bottom of their run. Directly
summing along the rows gives
\[
 \chess(\rho_{2b})=-b,\qquad \chess(\rho_{2b+1})=b+1.
\]
These values are distinct. This proves uniqueness of the $2$-core
and shows that equality of $\chess$ is equivalent to equality of
$2$-cores. If $t$ ends in $\lambda$, then
\begin{equation}\label{charge}
 \sum_{j=1}^{n}(-1)^{d_j(t)}=\chess(\lambda),
\end{equation}
since a removal contributes the negative of the contribution of
the removed box. This is an equality of integers.

\begin{lemma}\label{interval}
Let $n>0$. The support of the multiset of integers $d_j(t)$
is an interval of consecutive integers containing zero. If $e$ is
finite and odd and the endpoint has exceptional $2$-core, this
interval contains fewer than $e$ integers.
\end{lemma}
\begin{proof}
Let $\kappa$ be the union of the shapes visited by $t$. This is a
nonempty Young diagram. Every box in it was added at some step.
Thus the support of the additions is exactly
$[1-\ell(\kappa),\kappa_1-1]\cap\ZZ$, where $\ell$ is the number
of positive parts. A removal can enlarge that interval only by
adjoining $-\ell(\kappa)$. This proves the first assertion.

Suppose the endpoint has core $\rho_a$ satisfying~\eqref{exception}.
Then $\rho_a\subseteq\kappa$ and $|\kappa|\le n$. Starting from
$\rho_a$, each extra box can increase the length of the content
interval by at most one. Consequently the support of the whole word
has cardinality at most
\[
 (2a-1)+(|\kappa|-h_a)+1\le 2a+n-h_a<e.
\]
\end{proof}

\begin{proposition}\label{sep}
Let $t,t'$ be length $n$ up--down tableaux with arbitrary
endpoints $\lambda,\mu$. If their multisets of $d_j$ modulo $e$
coincide, then $\cl_n(\lambda)=\cl_n(\mu)$.
\end{proposition}
\begin{proof}
If $e$ is even or infinite, the integer on the left
of~\eqref{charge} can be read from the multiset of residues by
counting entries with multiplicity. Now let $e$ be finite and odd.
It suffices to consider the case in which $\lambda$ has exceptional
core. By Lemma~\ref{interval}, the support omits a residue, say
$\bar b$. Because both integer intervals contain zero, they lie in
the same connected component of
$\ZZ\setminus(b+e\ZZ)$, namely the component containing zero
in the integer line. Reduction modulo $e$ is injective on this
component of length $e-1$. The two integer multisets therefore
coincide. Use~\eqref{charge} once more.
\end{proof}

\section{A polynomial formula for the central projections}

Fix $n>0$. Write $\TT_n$ for the disjoint union of all
$\TT_n(\lambda)$ with $\lambda\in\PPall_n$. Define
\[
 w_d=\max_{1\le j\le n}|\{t\in\TT_n:d_j(t)=d\}|,
 \qquad w=\sum_{d\in\ZZ} w_d .
\]
The numbers $w_d$ vanish for $|d|>n$. They can be found by
counting paths on the Young graph.
A useful bound is $w\le n\sum_\lambda t_n(\lambda)$.
Let $I$ be the residues modulo $e$ represented by $d$ with $w_d>0$,
using the integers themselves for $e=\infty$. Put
\[
 M_b=\sum_{d\bmod e=b}w_d,\qquad \beta_b=\alpha_d(q)
          \quad(d\bmod e=b).
\]
For $a\in I$ choose $P_a(X)\in\kk[X]$ by
\begin{equation}\label{crt}
 P_a(X)\equiv\delta_{ab}\pmod{(X-\beta_b)^{M_b}}
 \qquad(b\in I).
\end{equation}
The $\beta_b$ are distinct, so the Chinese remainder theorem gives
a unique choice of degree less than $w$. Write $P_a=0$ for any
residue outside $I$.

For a value $C$ of $\cl_n$ on $\PPall_n$, let $\WW_C\subseteq I^n$
consist of all permutations of residue words of tableaux whose
endpoints have class $C$. We take a set, counting each
ordered tuple just once. These sets are disjoint by
Proposition~\ref{sep}. Define
\begin{equation}\label{poly}
 b_C=\sum_{(a_1,\ldots,a_n)\in\WW_C}\prod_{j=1}^n P_{a_j}(x_j).
\end{equation}
The expression is symmetric in the $x_j$, also in positive
characteristic, since any permutation of the variables permutes
the summands.

\begin{proposition}\label{projection}
The elements $b_C$ are orthogonal central idempotents of sum one.
On $L_n(\lambda)$, $b_C$ acts by $1$ for $\cl_n(\lambda)=C$ and
by $0$ otherwise.
\end{proposition}
\begin{proof}
Set $R=\kk[[z]]$, $u=q+z$ and $K=\overline{\kk((z))}$.
Denote by $B_{n,R}$ the algebra with parameter $u$ over $R$ and
by $B_{n,K}$ its extension to $K$. By freeness the map
$B_{n,R}\to B_{n,K}$ is injective. The quantum characteristic
of $u^2$ is infinite.

In $R[X]$ put
\[
 F_b(X)=\prod_{\substack{-n\le d\le n\\d\bmod e=b}}
 (X-\alpha_d(u))^{w_d},\qquad F=\prod_{b\in I}F_b .
\]
Factors in different groups have roots differing by a unit of $R$.
Thus the $F_b$ are pairwise comaximal. There are polynomials
$\widetilde P_a$ of degree less than $\deg F$ satisfying
$\widetilde P_a\equiv\delta_{ab}\bmod F_b$.
Their reductions equal the chosen $P_a$ by uniqueness.

For each $j$, the identity $F(x_j)=0$ holds over $K$.
To see this, order the standard basis of
\cite[Theorem~6.4]{RS} by a linear extension, taking the terms
strictly higher in its multiplication rule first. This gives a
filtration of the right regular module whose section at $\lambda$
is a direct sum of copies of $C_n(\lambda)$, one per left basis
index. By Cayley--Hamilton the characteristic polynomial of $x_j$
on a \emph{single} copy annihilates that entire section. The
product of these polynomials over $\PPall_n$ therefore annihilates
the regular module, by successively lowering the filtration.
Triangularity shows that this product is
\[
                  \prod_{t\in\TT_n}(X-\alpha_{d_j(t)}(u)).
\]
It divides $F(X)$ by the choice of $w_d$. This proves the identity
over $K$ and then over $R$ by injectivity. Commutativity of
the $x_j$ also holds over $R$ by the generic result. Thus for
fixed $j$ the $\widetilde P_a(x_j)$ form a complete set of
orthogonal projections. Form $\widetilde b_C$ over $R$ by
\eqref{poly} with the lifted polynomials. These are pairwise
orthogonal idempotents.

On the generic simple labelled by $\lambda\in\PP_n$, all the
diagonal entries of $\widetilde b_C$ are
$\delta_{C,\cl_n(\lambda)}$. Indeed the congruences compute each
entry by the word of its tableau, and disjointness was proved in
Proposition~\ref{sep}. An idempotent triangular operator with
constant diagonal zero or one is zero or the identity, respectively.
The class $C$ is a union of generic blocks, by the generic
$2$-core theorem. Let $c_C$ be the sum of those generic block
idempotents. Then
$(1-c_C)\widetilde b_C$ and $c_C(1-\widetilde b_C)$ are idempotents
annihilating every simple module over $K$. Both are zero because
the radical is nilpotent. Thus $\widetilde b_C=c_C$ over $K$.
This step proves centrality even though the algebra need not be
semisimple. Centrality and the sum-one identity descend first to
$R$ by injectivity and then to $\kk$ by reduction.

We verify the specialized labels without assuming any statement
about decomposition numbers. Let $\lambda\in\PP_n^e$, $r=|\lambda|$,
and take the maps $i,p$ in~\eqref{corn} over $R$. Consider the
image of $p\widetilde b_C i$ in $\HH_{r,R}$. Over $K$ it acts
on $S^\lambda_K$ as $\delta_{C,\cl_n(\lambda)}$, by~\eqref{corn}
for the generic simple of label $\lambda$. This scalar identity on
the free lattice $S^\lambda_R$ follows by injectivity, and therefore
holds on $S^\lambda_\kk$ and its quotient $D^\lambda$. Applying
\eqref{corn} over $\kk$ to the nonzero corner $L_n(\lambda)f$
gives the asserted scalar on $L_n(\lambda)$, since $b_C$ is a
central idempotent.
\end{proof}

Every class is represented by an $e$-restricted partition. For
nonempty staircase classes use the staircase itself. For the empty
core at positive even rank use $(1,1)$. For the principal class
the representatives in the introduction work. In particular
none of the idempotents in Proposition~\ref{projection} vanishes.

\subsection{Coefficient formulas}
There is a second way to evaluate the projections which avoids
listing permutations of paths. Write $[z^m]$ for Laurent coefficient
extraction. All factors below commute since they are polynomials
in the Jucys--Murphy elements.

\begin{proposition}\label{coeff}
For $e$ even or infinite and a core $\rho$ of the correct rank,
\begin{equation}\label{evenformula}
 b_\rho=[z^{\chess(\rho)}]\prod_{j=1}^n
       \left(\sum_{a\in I} z^{(-1)^a}P_a(x_j)\right).
\end{equation}
For odd finite $e$ and $b\in(\ZZ/e\ZZ)\setminus\{0\}$, let
$\widehat a_b$ be the representative of $a\ne b$ in the component
of $\ZZ\setminus(b+e\ZZ)$ containing zero. Put
\[
 G_b(z)=\prod_{j=1}^n
   \left(\sum_{a\in I\setminus\{b\}}
          z^{(-1)^{\widehat a_b}}P_a(x_j)\right).
\]
For each exceptional $\rho$ the formula is
\begin{equation}\label{oddformula}
 b_\rho=1-\prod_{b\in(\ZZ/e\ZZ)\setminus\{0\}}
            \left(1-[z^{\chess(\rho)}]G_b(z)\right).
\end{equation}
The remaining projection is $1-\sum_{\rho\ \mathrm{exceptional}}b_\rho$.
\end{proposition}
\begin{proof}
The ordered residue projections
\[
                 E_{\mathbf a}=\prod_{j=1}^n P_{a_j}(x_j)
                    \qquad(\mathbf a\in I^n)
\]
are orthogonal and sum to one. If no tableau has this ordered
residue word, $E_{\mathbf a}=0$. Indeed its lift to $K$ has zero
diagonal on every simple by triangularity and is an idempotent,
so acts by zero on all simples, hence belongs to the nilpotent
radical. Thus it is zero and so is its reduction.

On a surviving projection from a tableau $t$, the product in
\eqref{evenformula} acts by $z^{\chess(\lambda)}$ by
\eqref{charge}, with $\lambda$ the endpoint. For odd $e$, $G_b$
acts by zero if $b$ occurs. Otherwise all integer entries of $t$
lie in the specified component by Lemma~\ref{interval}, and the
action is again $z^{\chess(\lambda)}$. Each exceptional endpoint
omits at least one nonzero residue. The product of complementary
projections in \eqref{oddformula} therefore removes precisely
the desired summands, regardless of how many residues are omitted.
Uniqueness of the core of each charge proves both formulas.
\end{proof}

\section{Primitivity}

We must exclude any further splitting inside a class. We first
give the lifting argument explicitly.

\begin{lemma}\label{lift}
Let $R=\kk[[z]]$ and let $U$ be a finite free $R$-algebra.
Every central idempotent in $U/zU$ lifts to a central idempotent
of $U$.
\end{lemma}
\begin{proof}
Start with any lift $a$ and iterate $a\mapsto 3a^2-2a^3$.
The change is divisible by $a^2-a$ and the new defect of
idempotency is divisible by $(a^2-a)^2$, as polynomial identities
in one variable. Completeness gives a limiting idempotent $b$.
The $R$-module $bU(1-b)$ is a direct summand, being the image of
the projection $x\mapsto bx(1-b)$. Its reduction is zero by
centrality of the original idempotent. Nakayama's lemma gives
$bU(1-b)=0$, and likewise $(1-b)Ub=0$. Thus $b$ is central.
\end{proof}

\begin{lemma}\label{moves}
Let $b\in Z(B_n)$ be an idempotent. Its scalar function on the
simple labels $\PP_n^e$ extends to a function
$\epsilon:\PP_n\to\{0,1\}$ invariant under each of the following
moves.
\begin{enumerate}
\item Change a partition to another in $\PP_n$ with the same $2$-core.
\item At fixed size, replace a partition by one with the same
multiset of box contents modulo $e$.
\end{enumerate}
\end{lemma}
\begin{proof}
Lift $b$ by Lemma~\ref{lift} to a central idempotent
$\widetilde b$ in the deformation used in Proposition~\ref{projection}. Define
$\epsilon(\lambda)$ by its action on the generic simple of
label $\lambda$. This is defined even when $\lambda$ is not
$e$-restricted. Generic blocks give invariance under the first move.

For $r=|\lambda|>0$, take the image of $p\widetilde b i$ in
$\HH_{r,R}$. It acts on $S^\lambda_R$ by $\epsilon(\lambda)$
by the same corner and lattice argument as in
Proposition~\ref{projection}. Its reduction is a central
idempotent acting on $S^\lambda_\kk$ by the same scalar.
The Hecke block theorem gives invariance under the second move.
For an $e$-restricted $\lambda$ passage to the quotient $D^\lambda$
and~\eqref{corn} identify this scalar with that of $b$ on
$L_n(\lambda)$.
\end{proof}

\begin{lemma}\label{merge}
For odd finite $e$, all partitions in $\PP_n$ of class $\ast$
are connected by the moves of Lemma~\ref{moves}.
\end{lemma}
\begin{proof}
We give the rim argument, following the strategy of
\cite[Proposition~8.9]{BCV}, explicitly for arbitrary odd $e$.
Sliding a removable rim ribbon of length $e$ to a horizontal
strip of length $e$ at the end of the first row of the remaining
partition preserves the content multiset modulo $e$. Indeed a rim
ribbon runs northeast in unit steps and its contents are $e$
consecutive integers. A partition with such a removable ribbon
cannot have exceptional $2$-core. Its content interval contains
at least $e$ integers, whereas for a partition of size at most
$n$ with exceptional core $\rho_a$ that interval has length
at most $2a-1+n-h_a<e$.

We descend on the length $a$ of the staircase core. If $a=0$
or $1$, the first move reaches $(1,1)$ or $(1)$, respectively.
Only one of these alternatives has the prescribed parity. Suppose
$a\ge2$. By the first move we may start at $\rho_a$.

If $2a-1\ge e$, set $d=(e+1)/2\le a$. The bottom $d$ rows of
$\rho_a$ form $\rho_d$. Remove the ribbon
$\rho_d\setminus\rho_{d-2}$ from these rows and add $e$ boxes
to the first row of the remaining diagram, starting a row if it
is empty. The removed shape is connected, contains no $2$ by $2$
square, and has $2d-1=e$ boxes. The new diagram has a removable
horizontal domino, so its staircase core has size strictly less
than $h_a$. It also has a removable $e$-ribbon, so that core is
not exceptional.

If $2a-1<e$, failure of~\eqref{exception} implies $n\ge h_a+e-2a$.
The right side has parity opposite to $n$, so
$n\ge h_a+e-2a+1$. Add $e-2a+1$ boxes to the first row of
$\rho_a$. This is a positive even number, so it is the first
move. Removing the entire outer rim now leaves $\rho_{a-2}$.
Indeed the original rim had $2a-1$ boxes and the new strip extends
its top end, giving length $e$. Move this ribbon to the first row
of $\rho_{a-2}$ as before. At least $e-1$ of the new boxes can
be removed in horizontal dominoes, leaving a diagram of size
$h_{a-2}+1<h_a$. Thus the new partition has smaller staircase
core and again its removable $e$-ribbon precludes exceptionality.

In both cases the moves stay in $\PP_n$ and reach a strictly
smaller core length of class $\ast$. This completes the descent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{projection} separates all prescribed classes.
By Lemma~\ref{moves}, no central idempotent separates two labels
with the same $2$-core. Lemma~\ref{merge} gives the remaining
identifications for odd finite $e$. As blocks are the primitive
central summands, this proves the classification and primitivity.

For an arbitrary field $k$ of characteristic different from two
and $q\in k^\times$, the congruences~\eqref{crt} and
formula~\eqref{poly} already have coefficients in $k$. Extension
to an algebraic closure gives exactly the projections just proved
primitive. The identities descend by faithful scalar extension.
Any splitting into nonzero central summands over $k$ would survive
over its algebraic closure. The same reasoning over algebraically
closed extensions proves absolute primitivity.
\end{proof}

\begin{corollary}
The images of symmetric polynomials in the $x_j$ which are central
span $Z(B_n)/\rad Z(B_n)$ over $\kk$.
\end{corollary}
\begin{proof}
The center is a finite product of local Artinian $\kk$-algebras,
one for each block. Their residue fields are $\kk$ because $\kk$
is algebraically closed. The images of~\eqref{poly} are the
coordinate idempotents of this product modulo its radical.
\end{proof}

\begin{example}
At $e=5$ and $n=3$ the core $(2,1)$ is exceptional, since
$3<3+5-4=4$. At $n=5$ it joins the principal class. The first
move changes $(2,1)$ into $(4,1)$, and the second changes
$(4,1)$ into $(5)$. At $e=4$, the cores $(2,1)$ and $(1)$
remain separate at every odd rank at which both occur.
\end{example}

\section{Joint spectral spaces and block dimensions}
\label{sec:dimensions}

We write $b_{n,C}$ for $b_C$ in rank $n$ and set
$b_{0,\cl_0(\emp)}=\id_0$. We extend $t_n(\lambda)$ by zero
off $\PPall_n$, with $t_0(\emp)=1$. For a word
$\mathbf a\in I^n$, where $n>0$, let
\[
 t_n(\lambda,\mathbf a)=
 \big|\{t\in\TT_n(\lambda):d_j(t)\equiv a_j\bmod e
                         \text{ for all }j\}\big|.
\]
We give a dimension formula for the simultaneous generalized
eigenspaces of the right Jucys--Murphy action on rectangular
morphism spaces. These spaces are cut out by the ordered
idempotents $E_{\mathbf a}$ of Proposition~\ref{coeff}, since
the primary congruences \eqref{crt} give the individual generalized
eigenspace projections.

\begin{theorem}\label{words}
For $m\ge0$ and $n>0$,
\begin{align}
 \dim_\kk\big((\id_m A\id_n)E_{\mathbf a}\big)
     &=\sum_{\lambda\in\PPall_n}t_m(\lambda)t_n(\lambda,\mathbf a),
                                                  \label{joint}\\
 \dim_\kk\big((\id_m A\id_n)b_{n,C}\big)
     &=\sum_{\substack{\lambda\in\PPall_n\\\cl_n(\lambda)=C}}
                      t_m(\lambda)t_n(\lambda).   \label{oneside}
\end{align}
In particular \eqref{blockdim} holds, and $E_{\mathbf a}\ne0$
if and only if $\mathbf a$ is the residue word of an up--down
tableau of length $n$.
\end{theorem}
\begin{proof}
Work first over $K$ with the generic parameter $u$. We use
the split triangular decomposition of \cite[Lemmas~5.2--5.3,
Theorem~5.5]{RS}. In their notation
\[
 A=A^\sharp\otimes_{A_{\rm id}} A^+,\qquad
 A^\sharp=A^-\otimes_{A_{\rm id}} A^\circ,\qquad
 A_{\rm id}=\bigoplus_{d\ge0}K\id_d,
\]
as vector spaces via multiplication, with
$A^\circ=\bigoplus_{t\ge0}\HH_t$. In the first decomposition
the identification is left $A^\sharp$-linear. In the second it
is right $A^\circ$-linear. Here $A^\sharp$ consists of linear
combinations of diagrams with no caps, and $A^-$ has, in
addition, no crossings between through strands.

For $m-t=2s\ge0$, the space $\id_m A^\sharp\id_t$ is a free
right $\HH_t$-module of rank
\[
                  u_{m,t}=\frac{m!}{t!\,2^s s!}.
\]
Indeed, the diagrams in the $A^-$ factor are indexed by a
choice of $s$ disjoint pairs among $m$ points, with the other
$t$ points in order. For other $t$ put $u_{m,t}=0$.
The right $A^\sharp$-module $\id_m A^\sharp$ has the filtration
by source size at most $t$, since
$\id_t A^\sharp\id_{t'}=0$ for $t'>t$. Its $t$th section
is the above free module, inflated from $\HH_t$ by killing
all other components of $A^\sharp$.

Induction $-\otimes_{A^\sharp}A$ is exact by the first
decomposition, since it is tensoring over $A_{\rm id}$ with
$A^+$ on the underlying vector spaces. Follow it by evaluation
at $n$, which is also exact. The image of $\id_m A^\sharp$
is $\id_m A\id_n$. Let $f^\lambda$ be the number of ordinary
standard tableaux of shape $\lambda\vdash t$. The Hecke
algebra over $K$ is split semisimple, with $S^\lambda$
occurring $f^\lambda$ times in its right regular module.
The module induced from $S^\lambda$ and evaluated at $n$
is $C_n(\lambda)$ for $\lambda\in\PPall_n$, by
\cite[Lemma~6.6]{RS}. It is zero otherwise by the triangular
decomposition. Thus our filtration has
$u_{m,t}f^\lambda=t_m(\lambda)$ copies of this standard.
For the equality, the same induction applied at $m$ gives the
dimension of $C_m(\lambda)$ as $u_{m,t}f^\lambda$ using the
$A^+$ factor, which has the same count of pairs. The tableau
basis gives its dimension as $t_m(\lambda)$. At $m=t=0$
the equality is immediate.

The lifted projector $\widetilde E_{\mathbf a}$, formed with
the polynomials $\widetilde P_{a_j}$ of
Proposition~\ref{projection}, is triangular on $C_n(\lambda)$
with exactly $t_n(\lambda,\mathbf a)$ ones on its diagonal.
Its rank is this integer even in positive characteristic, since
an idempotent is diagonalizable and its characteristic polynomial
records the two multiplicities. Projection onto the image of an
idempotent is exact on right modules, so ranks add over the
filtration. Finally $\id_m A_R\id_n$ is finite free over the
local ring $R$, and the image and kernel of right multiplication
by the lift are direct summands, hence free. Their ranks are
unchanged after reduction. This proves \eqref{joint}.

Summing the orthogonal projections in \eqref{poly} gives
\eqref{oneside} by Proposition~\ref{sep}. For $m=n$ every
endpoint with a nonzero word count has $t_m(\lambda)>0$,
giving the last assertion.
\end{proof}

\begin{corollary}
A sum of distinct ordered residue projections is central precisely
when the occurring words selected are a union of entire classes
of endpoints. For a word with more than one possible endpoint
the class is well defined.
\end{corollary}
\begin{proof}
The last assertion follows from Proposition~\ref{sep}.
By Theorem~\ref{main}, a central idempotent is a sum of the
$b_{n,C}$. Multiply by each $E_{\mathbf a}$ and use orthogonality
and the nonvanishing test of Theorem~\ref{words}. Conversely,
the sum for any union of classes equals the sum of the
corresponding $b_{n,C}$.
\end{proof}

\subsection{Both boundaries}
For $m\ge n$ of equal parity, every class $C$ at $n$ maps to a
unique class $\sigma_{m,n}(C)$ at $m$, by keeping any of its
labels. For even or infinite $e$ this just keeps the core.
For odd finite $e$ an exceptional staircase at $n$
can lose its exceptionality at a larger rank, and a core in the
principal class cannot become exceptional there. These assertions
follow directly from \eqref{exception}.

\begin{lemma}\label{transfer}
If $m\ge n$ have the same parity, then for $x\in\id_m A\id_n$
and $y\in\id_n A\id_m$,
\[
 b_{m,D}x=x\!\!\sum_{\sigma_{m,n}(C)=D} b_{n,C},\qquad
 yb_{m,D}=\!\!\sum_{\sigma_{m,n}(C)=D} b_{n,C}y.
\]
\end{lemma}
\begin{proof}
If $n>0$, choose $i:n\to m$, $p:m\to n$ with $pi=\id_n$.
The central idempotent $p b_{m,D} i$ acts on each simple
$B_n$-module by precisely the scalar of the indicated sum,
using \eqref{corn} for its label evaluated at $m$. Central
idempotents with the same simple actions coincide, by nilpotence
of the radical. Since $b_{m,D}$ commutes with $ip$, the two
identities follow first for $i,p$, then for $x=(xp)i$ and
$y=p(iy)$ by centrality.

For $n=0<m$, every diagram from zero first creates a cup
and every diagram to zero last applies a cap. Thus the morphisms
factor linearly through object two. Its only block is the
one indexed by $\cl_2(\emp)$, so the result follows from the
case $n=2$. At $m=n=0$ it is immediate.
\end{proof}

\begin{theorem}\label{rect}
For arbitrary $m,n$ and block labels $D,C$ at the respective ranks,
\[
 \dim_\kk b_{m,D}(\id_m A\id_n)b_{n,C}
 =
 \sum_{\substack{\lambda\in\PPall_m\cap\PPall_n\\
                  \cl_m(\lambda)=D,\ \cl_n(\lambda)=C}}
            t_m(\lambda)t_n(\lambda).
\]
\end{theorem}
\begin{proof}
Opposite parities give zero on both sides. For $m\ge n>0$ the
formula follows from Lemma~\ref{transfer} and \eqref{oneside}.
For $m\ge n=0$ use that $\dim_\kk\id_m A\id_0=t_m(\emp)$ by
the diagram basis.

To reverse the boundaries use the anti-automorphism of $A$ from
\cite[\S5.4]{RS} which fixes each $\id_m$. It fixes each block
idempotent as well. Indeed the corresponding duality permutes
the simple labels of $B_m$ and preserves their minimal nonzero
evaluation rank, by \cite[Corollary~5.10(1)]{RS} and the
objectwise definition of the duality. For a nonempty label
this rank is its size by \cite[Lemma~5.7]{RS}. Hence the minimum
of these sizes on a block is preserved. At any fixed positive rank
the minima distinguish the blocks. They are $h_a$ for each
nonempty staircase class, $2$ for the empty core in even rank,
and $1$ or $2$ for the principal class in odd or even rank
when $e$ is odd and finite. These values are distinct among the
classes present, since the exceptional staircases have $a\ge2$.
At rank zero there is just one block. The anti-automorphism
therefore interchanges the spaces in the two orders, proving
the remaining cases.
\end{proof}

\begin{example}
Consider ranks three and five. At rank three the tableau counts
for $(1),(3),(2,1),(1,1,1)$ are $3,1,2,1$, respectively.
At rank five they are $15,10,20,10$. For $e=4$ and $e=5$ the
rank-three block of $(2,1)$ has dimension $2^2=4$, and the
other block has dimension $3^2+1^2+1^2=11$. Their respective
contributions to $\id_5 A\id_3$ have dimensions $2\cdot20=40$
and $3\cdot15+2\cdot10=65$.

At $e=5$ the two spaces land in a single rank-five block
of dimension $9!!=945$. At $e=4$ they land in distinct blocks.
The additional size-five labels with core $(2,1)$ are
$(4,1)$ and $(2,1,1,1)$, each with four standard tableaux.
The dimension of the rank-five block with this core is therefore
$20^2+2\cdot4^2=432$. The other block has dimension $513$.
\end{example}

\section{Passage to the category}

We give details of the passage between finite corners and locally
finite-dimensional modules. In this section write $L\sim L'$
for the equivalence relation generated by pairs of simple
subquotients of a common indecomposable module.
Here locally finite-dimensional means
$\dim_\kk M\id_m<\infty$ for every $m$ and modules are unital
in the sense $M=\bigoplus_m M\id_m$.

\begin{lemma}\label{ind}
If $L_n(\lambda)$ and $L_n(\mu)$ are in the same $B_n$-block,
then $L(\lambda)\sim L(\mu)$.
\end{lemma}
\begin{proof}
For an indecomposable finite-dimensional $B_n$-module $X$,
put $M=X\otimes_{B_n}\id_n A$. The spaces $M\id_m$ are finite
dimensional. We have $M\id_n=X$ canonically, and $M$ is generated
by $M\id_n$, so any direct sum decomposition restricts to one
of $X$ and any summand with zero restriction is zero. Thus $M$
is indecomposable.

For $U\subseteq V\subseteq X$ with $V/U$ simple, put
$N=VA/UA$, a subquotient of $M$. Its evaluation at $n$
is $V/U$ and generates $N$. The sum of all
submodules of $N$ vanishing at $n$ still vanishes there, and
the quotient by this sum is simple. Indeed, a submodule with
nonzero evaluation contains all the generators. This gives the
simple $A$-module corresponding to $V/U$. Applying this to a chain
of indecomposable modules linking the two simple $B_n$-modules
proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{catthm}]
Opposite parities give separate factors by the absence of morphisms
between them. The label $\emp$ is related to a label of size two.
In fact $\id_0 A$ is indecomposable since its
endomorphism algebra is $\kk$, and its evaluations at zero and
two are nonzero by the diagram basis. The subquotient argument
in Lemma~\ref{ind} applied at these two objects supplies both
labels.

For odd finite $e$, the bound $2a-1<e$ leaves only finitely many
possible exceptional staircases. For all sufficiently large $n$
none meets $n<h_a+e-2a$. Given two nonempty labels of the same
parity, evaluate at such a large $n$ of this parity. The finite
algebra has one block, so Lemma~\ref{ind} links the labels.

For $e$ even or infinite, the same lemma at sufficiently large
common rank links any two nonempty labels of the same $2$-core.
It remains to prove separation. Fix a staircase $\rho$. For $m>0$
let $b_m$ be the block idempotent of this core in $B_m$, or zero
if the core is absent. Set $b_0=\id_0$ for $\rho=\emp$ and
$b_0=0$ otherwise. We claim that
\begin{equation}\label{family}
 b_m x=x b_r\qquad(x\in\id_m A\id_r).
\end{equation}

For $m\ge r$ of equal parity this is the first assertion of
Lemma~\ref{transfer} since the class maps preserve the cores.
The second assertion gives the case $m\le r$. For opposite
parities the morphism space vanishes.

By~\eqref{family}, the maps $v\mapsto vb_m$ on the components of
any module define a module projection. An indecomposable module
is entirely in its image or its kernel, and the same holds for its
simple subquotients with that same choice. Distinct cores are
therefore separate. As the core varies, these projections are
orthogonal and sum to the identity at every object. This gives
the asserted product decomposition. Its inverse functor forms
the direct sum, which is locally finite-dimensional because
only finitely many of the projections are nonzero at a fixed
object.

Finally, any nonzero module has a simple subquotient. Choose a
nonzero evaluation, take a simple subquotient there, and apply
the subquotient argument of Lemma~\ref{ind} to the submodule
generated by this evaluation. If one of the proposed factors
split further as a nontrivial product, both new factors would
then contain simples. No indecomposable could have simple
subquotients in both, contradicting the connectedness just proved.
\end{proof}

\begin{remark}
Every nonsplit extension of two simples stays in one of these
factors. For finite quantum characteristic we make no assertion
that such extensions alone generate the full relation $\sim$.
Theorem~\ref{main} for finite algebras has no such qualification.
\end{remark}

\end{document}